\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\usepackage{xstring}
\newcommand{\rev}{59d245ca99e7ad59b9e19218bbc4eeb7bf67fb546b40bf972a7c565d04e933d9}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\Cp}{\C_p}
\newcommand{\eR}{[-\infty,\infty]}
\newcommand{\eint}{{\textstyle\int^{*}}}

\newcommand{\ess}{\operatorname{ess}}
\newcommand{\Kb}{\overline K}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\Imag}{Im}

\title{Unique limit distribution at the essential minimum of the modular Green height}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Limit distribution at the essential minimum of the modular Green height}

\hypersetup{
  pdftitle={Unique limit distribution at the essential minimum of the modular Green height},
  pdfauthor={Yifeng Li},
  pdfsubject={Let g be the Green function on C with g(j(tau)) = -log((4 pi Im tau)\textasciicircum 6 |Delta(tau)|) and h\_g its height on algebraic numbers. Assuming named theorems from the literature as hypotheses, we prove that one conjugation-invariant probability measure minimises the integral of g over the feasible measures of the linear programme of Burgos Gil, Menares, Qu and Sombra, with value the essential minimum of h\_g, and that Galois orbits of every injective sequence whose heights tend to that minimum converge to it, with p-adic and discriminant limits. We also prove two results on curves mapping to complex tori and abelian varieties. All statements are proved in Lean 4.},
  pdfkeywords={essential minimum, Faltings height, modular Green function, equidistribution, potential theory, Green kernel, abelian varieties, formal verification}
}

\setlist[enumerate]{label=(\alph*),align=left}

\begin{document}
\maketitle

\begin{abstract}
Let $g$ be the Green function on $\C$ with $g(j(\tau))=-\log\bigl((4\pi\Imag\tau)^6\lvert\Delta(\tau)\rvert\bigr)$ and $h_g$ its height on algebraic numbers. Assuming named theorems from the literature as hypotheses, we prove that one conjugation-invariant probability measure minimises $\int g\,d\nu$ over the feasible measures of the linear programme of Burgos Gil, Menares, Qu and Sombra, with value the essential minimum of $h_g$, and that Galois orbits of every injective sequence whose heights tend to that minimum converge to it, with $p$-adic and discriminant limits. We also prove two results on curves mapping to complex tori and abelian varieties. All statements are proved in Lean~4.
\end{abstract}


This note registers the three theorems of batch \texttt{B0221} of \cite{clarelab2026math}. Each
theorem assumes a list of statements from the literature, collected in a Lean structure whose
fields carry docstrings that state them in words and name their sources. Each theorem below states
exactly what its Lean statement states.

\section{Statements}\label{sec:statements}

\emph{Conventions.} $\eR$ carries the arithmetic of Mathlib, in which $\infty+(-\infty)=-\infty$.
For a measure $m$ and $f\colon X\to\eR$ we write
$\eint f\,dm=\int f^+\,dm-\int f^-\,dm\in\eR$ with both integrals in $[0,\infty]$. Integrals of real
functions are Bochner integrals, equal to $0$ for functions that are not integrable, and the real
logarithm has $\log0=0$; where $\log\lvert\cdot\rvert$ takes values in $\eR$ we put $\log0=-\infty$.
For $t\in\R$, $\log^+t=\log\max(1,\lvert t\rvert)$. Measures on topological spaces are Borel measures,
and convergence of probability measures is weak convergence, against bounded continuous real
functions. The essential minimum of $h\colon S\to\R$ on a set $S$ is
$\ess(h)=\sup_{T}\inf_{x\in S\setminus T}h(x)\in\eR$ over finite $T\subseteq S$.

\emph{Hypotheses.} \textup{(PI)} is the conjunction of the nineteen fields of the structure
\texttt{PlaneInputs}: the inequality $I(\mu)+I(\nu)-2I(\mu,\nu)\le0$, with equality only for $\mu=\nu$,
for compactly supported finite measures of equal mass with logarithmic energies
$I(\mu)=\eint\log\lvert z-w\rvert\,d\mu\,d\mu$ different from $-\infty$; the sub-mean value
inequalities, decreasing limits and Riesz decomposition of subharmonic functions; the vanishing on
polar sets of finite measures that vanish outside a closed disc centred at $0$ or have
$\int\log^+\lvert z\rvert\,d\mu<\infty$, with energy different from $-\infty$; the characterisation of fine neighbourhoods by thinness,
local connectedness of the fine topology, fine closedness of polar sets, the stability of fine
domains under removal of polar sets and the quasi-Lindel\"of property; Hausdorff dimension $0$ of
polar sets, Wiener's criterion, the Lipschitz bound and the basic properties of logarithmic capacity;
and the fine derivative, composition, inverse, identity, zero set and zero differential theorems for
finely holomorphic functions. The file names as sources the books of Saff and Totik, Ransford, and
Armitage and Gardiner, Fuglede's lecture notes, a paper of Fuglede, a paper of Fuglede, Groot and
Wiegerinck, a paper of Lyons and a survey of Gardiner. \textup{(FI)} is the structure \texttt{FaltingsInputs}: \textup{(PI)} with seven
fields, namely surjectivity of $j$ with fibres the $\mathrm{SL}_2(\Z)$-orbits and the orders of
$j-j(\tau_0)$ at $\tau_0$ (Serre's \emph{Course in Arithmetic}, as the file names it), the estimate
$\lvert g(z)-\log\lvert z\rvert+6\log\log\lvert z\rvert\rvert\le c$ for $\lvert z\rvert\ge3$ with
$g(\bar z)=g(z)$, the inequality $g(0)<\ess(h_g)$ (for which the file names \cite[Theorem~1, p.~3]{BMRFaltings}, stated there for the Faltings height), the description of log-weak limits of Galois orbits of
algebraic integers \cite[Theorem~4.1, p.~18]{BMQSGap} and, for every continuous
conjugation-invariant $g'$ with $g'(z)=\log\lvert z\rvert+o(\log\lvert z\rvert)$, strong duality
\cite[Theorem~6.5, p.~28]{BMQSGap} and a sequence of distinct algebraic integers
with $h_{g'}\to\ess(h_{g'})$ \cite[Corollary~6.6, p.~28]{BMQSGap}. \textup{(RI)} is the structure
\texttt{RigidityInputs}: \textup{(PI)} with five fields, namely the ACL characterisation of $W^{1,2}_{\mathrm{loc}}$, continuity of
$W^{1,2}_{\mathrm{loc}}$ maps of finite distortion into the unit sphere of $\R^3$, hypoellipticity of
$\bar\partial$, the structure of analytic curves in products of compact Riemann surfaces, and the
existence of nonconstant meromorphic functions on compact Riemann surfaces; the file names Ziemer,
Goldstein, Haj\l{}asz and Pakzad, H\"ormander, Griffiths and Harris, and Forster.

\emph{The modular Green height.} Let $j=E_4^3/\Delta$ on the upper half plane, with $E_4$ the
normalised Eisenstein series of weight~$4$ and $\Delta(\tau)=e^{2\pi i\tau}\prod_{n\ge1}(1-e^{2\pi in\tau})^{24}$. Let
$g\colon\C\to\R$ be $g(z)=-\log\bigl((4\pi\Imag\tau)^6\lvert\Delta(\tau)\rvert\bigr)$ for a point
$\tau$ with $j(\tau)=z$ chosen for each $z$, and $g(z)=0$ if there is none. For $\alpha\in\C$
algebraic over $\Q$ let $P_\alpha\in\Z[x]$ be the primitive multiple of its minimal polynomial with
positive leading coefficient $A_\alpha$, $d_\alpha=\deg P_\alpha$, $O(\alpha)$ the multiset of
complex roots of the minimal polynomial, $h_g(\alpha)=\bigl(\log A_\alpha+\sum_{\beta\in
O(\alpha)}g(\beta)\bigr)/d_\alpha$, and $\delta_\alpha$ the uniform probability measure on
$O(\alpha)$; $\ess(h_g)$ is taken over the algebraic numbers. Probability measures $\mu_n$
\emph{converge log-weakly} to $\mu$ if $\int f\,d\mu_n\to\int f\,d\mu$ for every continuous
$f\colon\C\to\R$ with $\lvert f(z)\rvert\le c(1+\log^+\lvert z\rvert)$ for some $c$. A probability
measure $\nu$ on $\C$ is \emph{feasible} if it is invariant under complex conjugation,
$\int\log^+\lvert z\rvert\,d\nu<\infty$ and $\eint\log\lvert Q(z)\rvert\,d\nu(z)\ge0$ for every nonzero
$Q\in\Z[x]$. For a prime $p$, let $\mathbf A_p$ be the space of multiplicative functions
$\lVert\cdot\rVert_x\colon\Cp[x]\to[0,\infty)$ satisfying the triangle inequality and extending the
absolute value of $\Cp$, with the topology of pointwise convergence, and $\mathbf P_p$ its one-point
compactification. The Gauss point $\zeta_p$ is $R\mapsto\lvert R\rvert_{\mathrm G}$, the largest
absolute value of a coefficient of $R$, and $\rho_p(\alpha)$ is the uniform probability measure on
the points $R\mapsto\lvert R(\beta)\rvert_p$ over the roots $\beta$ of $P_\alpha$ in $\Cp$, with
multiplicity.

\begin{theorem}[Unique limit distribution at the essential minimum of the modular Green height]\label{thm:faltings}
Assume \textup{(FI)}. There is a probability measure $\mu$ on $\C$ with the following properties.
\begin{enumerate}
\item A probability measure $\mu'$ on $\C$ equals $\mu$ if and only if $\mu'$ is invariant under
  complex conjugation, vanishes outside a closed disc centred at $0$, satisfies
  $\int g\,d\mu'=\ess(h_g)$ and $\eint\log\lvert z-w\rvert\,d\mu'(z)\,d\mu'(w)=0$, and for every
  injective sequence $(\alpha_n)$ of algebraic numbers with $h_g(\alpha_n)\to\ess(h_g)$ in $\eR$:
  $\delta_{\alpha_n}$ converges log-weakly to $\mu'$; $\log A_{\alpha_n}/d_{\alpha_n}\to0$;
  $\log\lvert\disc P_{\alpha_n}\rvert/d_{\alpha_n}^2\to0$; and for every prime $p$,
  $\rho_p(\alpha_n)\to\delta_{\zeta_p}$ on $\mathbf P_p$, and for every nonzero $R\in\Cp[x]$ and
  $\varepsilon>0$ the proportion of the roots $\beta$ of $P_{\alpha_n}$ in $\Cp$, with multiplicity,
  with $\bigl\lvert\lvert R(\beta)\rvert_p-\lvert R\rvert_{\mathrm G}\bigr\rvert>\varepsilon$ tends to $0$.
\item $\ess(h_g)$ is the least element of $\{\int g\,d\nu:\nu\text{ feasible}\}$.
\item A probability measure $\nu$ on $\C$ is feasible with $\int g\,d\nu=\ess(h_g)$ if and only if
  $\nu=\mu$.
\end{enumerate}
\end{theorem}

\emph{Curves in complex tori.} A \emph{compact Riemann surface} is a compact connected Hausdorff
space $Y$ with a complex analytic atlas. Let $\Lambda\subset\C^q$ be a discrete subgroup spanning
$\C^q$ over $\R$ and $T=\C^q/\Lambda$. A map $f\colon Y\to T$ is holomorphic if around every point of
the target of every chart $e$ of the atlas there is a holomorphic $U$ on an open set $D$ contained in the target with
$U(z)\bmod\Lambda=f(e^{-1}(z))$ on $D$ (a \emph{lift}). For a positive definite Hermitian
$q\times q$ matrix $H$, $\omega$ is the \emph{pullback measure} if it is a probability measure and
there is $c>0$ with $\omega(e^{-1}(A))=\int_Ac\,U'(z)^*HU'(z)\,dz$ for every chart $e$, lift $(D,U)$
and Borel $A\subseteq D$. A function $k\colon Y\times Y\to\eR$ is a \emph{Green kernel} of $\omega$ if
it is symmetric, $k(x,x)=-\infty$, $k$ is finite off the diagonal and, read in any two charts,
smooth there; in every chart $e$, $k(e^{-1}z,e^{-1}w)=R(z,w)+\log\lvert z-w\rvert$ for $z\ne w$ with $R$
smooth; for every chart $e$, every $p\in Y$ and every smooth $\chi$ with compact support in the target
of $e$, $z\mapsto k(e^{-1}z,p)\Delta\chi(z)$ is integrable on the target of $e$ and, integrating there,
$\frac1{2\pi}\int k(e^{-1}z,p)\Delta\chi(z)\,dz=\tilde\chi(p)-\int\tilde\chi\,d\omega$, where
$\tilde\chi=\chi\circ e$ on the source of $e$ and $0$ elsewhere; and $\eint k(\cdot,p)\,d\omega=0$
for every $p$. A set $E\subseteq\C$ is \emph{polar} if every $x\in\C$ has a disc $B$ around it and a
subharmonic $s$ on $B$, not identically $-\infty$, with $s=-\infty$ on $E\cap B$; here $s\colon
B\to[-\infty,\infty)$ is subharmonic if it is upper semicontinuous and each $z\in B$ has $\rho>0$
with $s(z)\le\frac1{2\pi}\eint s(z+re^{i\theta})\,d\theta$, integrating over $\theta\in(0,2\pi]$, for $0<r<\rho$. A set
$E\subseteq Y$ is \emph{polar in every chart} if $e(E\cap\operatorname{source}e)$ is polar for every
chart $e$ of the atlas.

\begin{theorem}[Polar maximum sets of atomic Green potentials on curves in complex tori]\label{thm:rigidity}
Assume \textup{(RI)}. Let $Y$ be a compact Riemann surface, $f\colon Y\to\C^q/\Lambda$ a nonconstant
holomorphic map, $H$ a positive definite Hermitian $q\times q$ matrix, $\omega$ the pullback measure
and $k$ a Green kernel of $\omega$. Let $J$ be countable, $(p_j)_{j\in J}$ distinct points of $Y$ and
$c_j>0$ with $\sum_jc_j=1$ and $\sum_j(1+\log^+(1/c_j))^{-1}<\infty$. Put
$u(z)=\eint k(z,w)\,dm(w)$ with $m=\sum_jc_j\delta_{p_j}$. Then
$\{z\in Y:u(z)=\sup_Yu\}$ is polar in every chart.
\end{theorem}

\emph{Curve realizations.} Let $K$ be a number field with algebraic closure $\Kb$, $G$ the group of
automorphisms of $\Kb$ over $K$ and, for an intermediate field $F$ finite over $K$, $G_F$ its fixing
subgroup. A \emph{local base} $b$ is an embedding $K\to\C$ or a prime $p$ with an embedding
$K\to\Cp$; a \emph{lift} of $b$ is an embedding of $\Kb$ into $\C$ or $\Cp$ extending it. The places
$v$ of $F$ are its infinite places and the nonzero primes of its ring of integers, with
$n_v=[F_v:\Q_v]/[F:\Q]$. An \emph{embedding choice} gives for every place $v$ a base $b_v$ and a lift
$\iota_v$ inducing $v$: an embedding into $\C$ whose restriction to $F$ gives the infinite place $v$, or for $v=P$ an embedding into $\Cp$ with $P=\{x:\lvert\iota_v(x)\rvert<1\}$ in the ring of integers. A \emph{curve realization} $C$ consists of: a set $X$ with an action of $G$,
$d\in\N$ and $H\colon X\to\R$; for every embedding $K\to\C$ data $(Y,\Lambda,f,H,\omega,k)$ as in
\cref{thm:rigidity}, and for every local base at a prime a compact Hausdorff space with a measure
$\omega$, a kernel $k$ with values in $\eR$, a skeleton with a retraction, a real kernel
$k_\Gamma$, a function $\mathrm{meet}$ with values in $[0,\infty]$ and truncation maps; the local
space $X_b$ of $b$ is the surface or this space, with maps $\mathrm{pt}_{b,\iota}\colon X\to X_b$; a
real vector space of classes with a linear $G$-action, a bilinear form $\langle\cdot,\cdot\rangle$
and classes $[x]$ of points; a real vector space of bundles $N$ with subspaces of bundles defined over
$F$, a degree, a class map, heights $h_N\colon X\to\R$, curvatures, a bilinear intersection form, an
element $\bar L$, bundles $O(y)$ of points and $O(\varphi)$ of families of local functions; and sets
of sections of level $n$ over $F$ with norms $\lVert s\rVert_{b,\iota}\colon X_b\to\R$ and finitely
supported divisors. The \emph{curve hypotheses} are the twenty-one fields of the structure
\texttt{CurveHypotheses} of \texttt{Statements/Curves.lean}: finiteness of orbits, infiniteness and
countability of $X$; equivariance and injectivity of $\mathrm{pt}$; $d>0$, nonnegativity,
invariance and the Northcott property of $H$ and the bound
$\langle[x],[x]\rangle\le c(H(x)/d+c)$; symmetry, positive definiteness and invariance of
$\langle\cdot,\cdot\rangle$, equivariance of $[\cdot]$ and finite dimension of the $G_F$-invariant
classes; at every embedding into $\C$, $f$ holomorphic and nonconstant, $H$ positive definite,
$\omega$ the pullback measure and $k$ a negative definite Green kernel of $\omega$; at every prime,
the skeleton, retraction, meet and truncation axioms, the formula of $k$ through $k_\Gamma$ and meet with $k_\Gamma$ continuous,
symmetry, upper semicontinuity, boundedness above and negative definiteness of $k$, $\omega$ a
probability measure on the skeleton with $\eint k(x,\cdot)\,d\omega=0$, a single skeleton point $\zeta$
with $\omega=\delta_\zeta$ and $k_\Gamma=0$ outside a finite set of primes, metrizability and finiteness of meet at distinct
points; the height, curvature, intersection, flat intersection (Faltings and Hriljac) and
decomposition formulas and the degrees and classes of $\bar L$, $O(y)$ and divisors of sections; and
an approximation of $\lambda$ by sections. In the docstrings
$X$ is the set of $\Kb$-points of a curve over $K$ with a map to an abelian variety, $H$ a Néron--Tate
height pulled back, $X_b$ the complex or Berkovich analytic curve, $\langle\cdot,\cdot\rangle$ the
Néron--Tate pairing and the bundles adelic line bundles; \cref{thm:curves} is stated for all data.

Let $\lambda=\ess(H)$ and $e=\lambda/d$ (by the last hypothesis $\lambda\in\R$), and let
$\kappa$ be the self-intersection of $\bar L$. For $x\in X$ with finite orbit $G_Fx$, $m_v(x)$ is the
uniform probability measure on $\mathrm{pt}_{b_v,\iota_v}(G_Fx)$, $t_x$ the average of $[y]$ over
$y\in G_Fx$, and $\langle\varphi\rangle_x$ the average of $\varphi\circ\mathrm{pt}_{b_v,\iota_v}$ over
$G_Fx$; for infinite orbits they are $\delta_{\mathrm{pt}(x)}$, $[x]$ and $\varphi(\mathrm{pt}(x))$. A
\emph{curve image} of $C$ is a set $Z$ with a $G$-action, $H_Z\colon Z\to\R$, a map $\nu\colon X\to
Z$, topological spaces $S_b$ with maps $\pi_b\colon X_b\to S_b$ and $\mathrm{pt}_{b,\iota}\colon
Z\to S_b$, with orbit averages on $Z$ defined as on $X$; its hypotheses are that $\nu$ is
equivariant, surjective and injective outside a finite set, $H_Z\circ\nu=H$, each $\pi_b$ is
continuous and $\pi_b\circ\mathrm{pt}_{b,\iota}=\mathrm{pt}_{b,\iota}\circ\nu$.

\begin{theorem}[Common limits at the essential minimum for data of curves mapping to abelian varieties]\label{thm:curves}
Assume \textup{(RI)}. Let $C$ be a curve realization over $K$ and $\Kb$ satisfying the curve
hypotheses, $F$ an intermediate field finite over $K$ and $(b_v,\iota_v)_v$ an embedding choice.
There are probability measures $\mu_v$ on $X_{b_v}$, a $G_F$-invariant class $t$ and
$\ell\colon\{\text{bundles}\}\to\R$ with the following properties.
\begin{enumerate}
\item For every injective sequence $(x_n)$ in $X$ with $H(x_n)\to\lambda$ in $\eR$:
  $m_v(x_n)\to\mu_v$ for every $v$, $\langle t_{x_n}-t,t_{x_n}-t\rangle\to0$, and
  $h_N(x_n)\to\ell(N)$ for every bundle $N$ defined over $F$.
\item For every finite set $V$ of places of $F$ that contains all infinite places and such that at
  every finite place $v\notin V$ the measure $\omega$ of $X_{b_v}$ is a Dirac measure and $k\le0$,
  \[
    \sum_{v\in V}n_v\eint k\,d(\mu_v\otimes\mu_v)=\langle t,t\rangle-2e+\kappa .
  \]
\item There are no $r\in\N$, sections $s_i$ of levels $m_i\ge1$ over $F$, reals $a_i>0$ with
  $\sum_ia_im_id=1$ and reals $b_v$ with
  $\sup_{y\in X_{b_v}}\sum_ia_i\log\lVert s_i\rVert_{b_v,\iota_v}(y)=b_v$ in $\eR$, with $\log0=-\infty$, for every $v$ and
  $\sum_vn_vb_v=-e$ as an unconditionally convergent sum.
\item For every curve image satisfying its hypotheses and every injective sequence $(z_n)$ in $Z$
  with $H_Z(z_n)\to\ess(H_Z)$ in $\eR$: for every $v$ and every bounded continuous
  $\varphi\colon S_{b_v}\to\R$ the averages of $\varphi\circ\mathrm{pt}_{b_v,\iota_v}$ over $G_Fz_n$
  tend to $\int\varphi\circ\pi_{b_v}\,d\mu_v$; and every sequence $(x_n)$ with $\nu(x_n)=z_n$
  satisfies $\langle t_{x_n}-t,t_{x_n}-t\rangle\to0$ and $h_N(x_n)\to\ell(N)$ for every bundle $N$
  defined over $F$.
\end{enumerate}
\end{theorem}

\section{Earlier work}\label{sec:earlier}

\emph{\Cref{thm:faltings}.} \cite[Section~6.5, pp.~31--32]{BMQSGap} brings the stable Faltings
height $h_F$ of the elliptic curve with $j$-invariant $\alpha$ to the linear programme of strong
duality in \textup{(FI)} with the Green function $g$; Theorem~6.13 there gives
$12\ess(h_F)$ as the infimum of $\int g\,d\mu$ over the measures that are log-weak limits of Galois
orbits of algebraic integers, and Theorem~6.16 there attains $\ess(h_F)$ by a sequence of elliptic
curves with good reduction everywhere. By \cite[Remark~5.5, p.~24]{BMQSGap} a measure realising the
optimal value may not exist, with an example in Section~6.4 there, and need not be unique when it
exists. New are that for $g$ the minimum is attained at exactly one measure, and that every
injective sequence of algebraic numbers with heights tending to $\ess(h_g)$ has Galois orbits
converging log-weakly to it, with the limits of leading coefficients and discriminants and the
$p$-adic limits of (a).

\emph{\Cref{thm:rigidity}.} \cite[Theorem~1.3, p.~913]{LWGreen} states that the Green function of a
flat torus has at most five critical points. \Cref{thm:rigidity} concerns every nonconstant
holomorphic map of a compact Riemann surface to a complex torus, every positive definite form and
countable families of atoms.

\emph{\Cref{thm:curves}.} \cite[Theorem~3.1, p.~34]{YuanBig} proves equidistribution of the Galois
orbits of generic sequences whose heights tend to the height of the variety, for an ample line
bundle with a semipositive metric. \cite[Theorem~6.9, p.~31]{BSApprox} proves, for an adelic divisor
with big geometric divisor and a sequence of semipositive approximations satisfying its condition~(6.3), that the essential
minimum function is differentiable there, and deduces the equidistribution of small generic
sequences at every place. \Cref{thm:curves} holds for all data satisfying the curve hypotheses; new are the common limits at the essential minimum
of measures, classes and heights, the energy identity (b), the absence of a representation by
sections (c) and the limits on curve images (d).

\section{Lean}\label{sec:lean}

{\raggedright The formal proofs are in the directory \path{batches/B0221} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev/batches/B0221}{\texttt{\rev}}, at which the batch was
last changed. The file \path{batches/B0221/B0221/Statements/Main.lean} states
\cref{thm:faltings,thm:rigidity,thm:curves} as the propositions
\texttt{B0221.FaltingsHeightEquidistribution}, \texttt{B0221.AnalyticRigidity} and
\texttt{B0221.AbelianCurveEquidistribution}; the hypotheses are the structures
\texttt{B0221.FaltingsInputs} and \texttt{B0221.PlaneInputs} in \path{Statements/Inputs.lean},
\texttt{B0221.RigidityInputs} in \path{Statements/Rigidity.lean}, and
\texttt{B0221.CurveRealization}, \texttt{B0221.CurveHypotheses}, \texttt{B0221.CurveImage} and
\texttt{B0221.CurveImageHypotheses} in \path{Statements/Curves.lean}. The statement modules import
only Mathlib and one another. The file \path{batches/B0221/B0221/Verify.lean} proves them as the theorems
\texttt{B0221.R0600}, \texttt{B0221.R0601} and \texttt{B0221.R0602} and prints their axioms. The
batch carries no other batch and is built with Lean~4 version~4.36.0 and Mathlib at commit
\texttt{fc4f59e577feb1a4956671bc04ac18aaaf8cd842}.\par}

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\end{document}